\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.98in,bottom=.96in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}

\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\hfill{\small\sffamily\color{dim}\releasedate}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}

\pdftrailerid{}
\newcommand{\shorttitle}{How often do two scattering solutions meet?}
\newcommand{\releasedate}{3 January 2027}
\newcommand{\til}[1]{\tilde\lambda_{#1}}
\newcommand{\an}[1]{\langle #1\rangle}
\newcommand{\rP}{\rho(P)}
\newcommand{\rR}{\rho(R)}
\newcommand{\Phid}{\det\nolimits'\Phi}
\newcommand{\data}[1]{{\small\ttfamily #1}}
\newenvironment{picturebox}{\par\medskip\noindent\begin{minipage}{\linewidth}\centering}{\end{minipage}\par\medskip}
\newcommand{\topic}[1]{\par\medskip\noindent{\sffamily\small\bfseries\color{wave}#1}\par\nobreak\smallskip\noindent\ignorespaces}

\hypersetup{pdftitle={How often do two scattering solutions meet?},pdfauthor={Adam Guetz},
pdfsubject={Folds and crossings of the solutions of the scattering equations in four dimensions}}
\begin{document}
\pdfbookmark[1]{How often do two scattering solutions meet?}{paper.front}
\front{How often do two scattering solutions meet?}{Folds and crossings for the scattering equations in four dimensions}
\noindent
When particles collide, the chance of each outcome comes from a number
called an amplitude. One recipe for amplitudes starts with a question of
balance~\cite{CHY}. Put a point on a circle for each of $n$ massless
particles, and let every two points push or pull each other with a force that depends
on the momenta. All forces balance in $(n-3)!$ positions, if we also allow
complex ones. These positions are the solutions of the \emph{scattering
equations}, and the amplitude is a sum over them. (For a first introduction
see \href{https://learnedresponselabs.github.io/explainers/what-is-a-disk/}{What
is a disk?})

When the momenta move, the solutions move too, and from time to time two of
them meet. How often? In our world of three dimensions of space and one of
time the solutions form $n-3$ families, and there are two ways to meet. At a \emph{fold} two solutions of the same
family merge, like the two square roots of a number that passes through
zero. At a \emph{crossing} a solution of one family meets one of the next
family, and both move on as if nothing had happened. Figure~\ref{fig:real} shows all meetings in an example with
six particles. For eight particles we find $314$ crossings and $912$ folds.

\begin{picturebox}
\includegraphics[width=\linewidth]{real.pdf}
\captionof{figure}{\textbf{Six solutions, 21 meetings.} The momenta of six
particles move along a line. Time runs to the right, and the right edge
continues on the left. The clock is set so that the meetings are evenly
spaced. The height shows one of the six points on its circle while three
others are held fixed, so the top and the bottom are the same place.
Families~1 and~3 have one solution each. Family~2 has four, and together
they form one closed curve. Between the folds a vertical line meets it four,
two or zero times, and the missing solutions are complex. Where a curve passes behind
another, the points not shown differ. There are no other meetings, not even
at complex times. The spinors are real here, which means two directions of
space and two of time.}
\label{fig:real}
\end{picturebox}

The difference matters. Take particles without spin in a fixed cyclic
order (biadjoint scalars, with this order on both sides). Each solution
contributes a fraction to the amplitude, and the denominator is zero where
the solution meets another one. At a fold two fractions of the same family
become infinite with opposite signs, and their sum stays finite. At a
crossing each of the two families has only one such fraction. So the sum
over a single family has a pole there. This pole has no meaning in physics,
and only the neighboring family cancels it~\cite{CZ}. The crossings of a
family are its \emph{false poles}, also called spurious.

\topic{The counts}
Number the families $d=1,\dots,n-3$. Family $d$ has $A(n-3,d-1)$
members~\cite{CHYthree}. Here $A(m,j)$ is the number of ways to write
$1,\dots,m$ in a row so that exactly $j$ of the numbers have a smaller
right neighbor, and $A(0,0)=1$.

The momentum of particle $i$ is a product of two spinors $\lambda_i$ and
$\til i$. We fix all $\lambda_i$ and move the $\til i$ along a general
line, which Section~\ref{sec:families} describes. Time may be complex, and
we count the meetings at all complex times. Write
$N_{s,p}=A(s-2,p-1)\,A(n-s-2,d-p-1)$.

\begin{theorem}\label{thm:each}
Let $n\ge5$. On a general line only neighboring families meet. For
$2\le d\le n-3$ the families $d-1$ and $d$ have
\[
 X_d=\sum_{s=2}^{n-2}\sum_{p=1}^{d-1}\Bigl[\tbinom{n-2}{s-1}\,p\,(d-p)
 -\tbinom{n-2}{s}\,p^2\Bigr]N_{s,p}
\]
crossings. Put $X_1=X_{n-2}=0$. The number $F_d$ of folds in family $d$
is given by
\[
 F_d+X_d+X_{d+1}=(n-3)\,A(n-3,d-1)+\sum_{s=2}^{n-2}\sum_{p=1}^{d-1}
 \Bigl[n\tbinom{n-2}{s-1}-\tfrac32\tbinom ns\Bigr]N_{s,p}.
\]
\end{theorem}

A place where $r$ solutions merge counts as $r-1$ folds. By a theorem of
Ryabinky \cite[Theorem~3.3]{Ry} $r$ is always $2$ on a general line, and at a
crossing both solutions move on smoothly.

For five particles each family has one member, and there are no folds. The
first sum has two terms, for $s=2$ and $s=3$, and gives
$(3-3)+(3-1)=2$. So the two solutions meet twice, namely when the five momenta lie in a space
of three dimensions. Table~\ref{tab:counts} goes up to $n=9$.

\begin{picturebox}\small
\captionof{table}{\textbf{Crossings of neighbors, and folds in each
family.}}\label{tab:counts}
\vspace{2pt}
\begin{tabular}{@{}rlll@{}}
\toprule
$n$&members of the families&crossings&folds\\
\midrule
5&1, 1&2&none\\
6&1, 4, 1&3, 6&0, 12, 0\\
7&1, 11, 11, 1&4, 34, 11&0, 48, 62, 0\\
8&1, 26, 66, 26, 1&5, 124, 168, 17&0, 140, 568, 204, 0\\
9&1, 57, 302, 302, 57, 1&6, 372, 1310, 606, 24&0, 360, 3244, 3730, 558, 0\\
\bottomrule
\end{tabular}
\end{picturebox}

\begin{picturebox}
\includegraphics[width=\linewidth]{eight.pdf}
\captionof{figure}{\textbf{Eight particles.} The five families with the
numbers of their members. A ring between two families counts their
crossings, and a dot below a family counts its folds.}
\label{fig:eight}
\end{picturebox}

Take the third family of eight particles in Figure~\ref{fig:eight}. The sum
over its 66 members has $124+168=292$ false poles on the line. The sum over
all 120 solutions has at most 20 poles, one for each diagonal of an octagon.

\begin{theorem}\label{thm:all}
Let $H_m=1+\frac12+\dots+\frac1m$. All families together have
\[
 \sum_dX_d=\frac{(n-2)!}{36}\,\bigl(6H_{n-2}+1\bigr)
\]
crossings, and the number of folds follows from
\[
 \sum_dF_d+2\sum_dX_d=2\,(n-3)\,(n-3)!\,\bigl(H_{n-3}-1\bigr).
\]
\end{theorem}

The second formula is Ryabinky's \cite[Theorem~3.3]{Ry}. There every
crossing counts twice, for a good reason: if we push the line out of four
dimensions in a general direction, a crossing opens into two folds. By the two formulas there are $1.3$ folds
for each crossing when $n=6$, $3.8$ when $n=10$ and $7.3$ when $n=100$. In
the limit there are ten.

\topic{The other spinors}
We could also fix all $\til i$ and move the $\lambda_i$. This turns the
order of the families around: family $d$ becomes family $n-2-d$. So the
families $d-1$ and $d$ now have $X_{n-1-d}$ crossings.

\begin{theorem}\label{thm:other}
For $2\le d\le n-3$ we have
$X_{n-1-d}-X_d=\dfrac n2\,(n-1-2d)\,A(n-4,d-2)$.
\end{theorem}

The momenta for which the families $d-1$ and $d$ meet form one irreducible
hypersurface \cite[Theorem~3.3]{Ry}. So its degree is $X_d$ in the brackets
$[ij]$ of the $\til i$ and $X_{n-1-d}$ in the brackets $\an{ij}$ of the
$\lambda_i$. For $d=2$ it is an old friend. Up to simple factors, the
simplest amplitude of $n$ gravitons~\cite{Hodges} is the denominator
$\Phid$ of Section~\ref{sec:meet} for family~1. So it vanishes where the
families $1$ and $2$ meet. The degrees $X_2=n-3$ and
$X_{n-3}=\frac12(n^2-3n-6)$ of its numerator are known~\cite{KOPTZ}.

\section{Families}\label{sec:families}

The momentum of particle $i$ is the matrix $\lambda_i\til i^{\,T}$, where
$\lambda_i$ and $\til i$ are vectors in $\C^2$, and all momenta add up to
zero. Write $\an{ij}$ and $[ij]$ for the determinants of
$\lambda_i,\lambda_j$ and of $\til i,\til j$, and let
$s_{ij}=\an{ij}[ij]$. Different numbers $x_1,\dots,x_n$ are a
\emph{solution} if
\begin{equation}\label{eq:scattering}
 \sum_{j\ne i}\frac{s_{ij}}{x_i-x_j}=0\qquad\text{for all }i.
\end{equation}
M\"obius maps carry solutions to solutions, and we do not distinguish
these. Consider the matrix of polynomials
\[
 K(x)=\sum_i\lambda_i\til i^{\,T}\prod_{j\ne i}(x-x_j).
\]
Its degree is at most $n-2$, since the momenta add up to zero. If we divide
its determinant by $\prod_j(x-x_j)^2$, we get the sum of all
$s_{ij}/((x-x_i)(x-x_j))$ with $i<j$, and the residue at $x_i$ is the left
side of \eqref{eq:scattering}. So the $x_i$ are a solution exactly if
$\det K(x)=0$ for all $x$. In this case $K=PR^{\,T}$ with two vectors $P$
and $R$ of polynomials. At $x=x_i$ we read off
\begin{equation}\label{eq:maps}
 \lambda_i=c_i\,P(x_i),\qquad \til i=\frac{R(x_i)}{c_i\,f_i},\qquad
 f_i=\prod_{j\ne i}(x_i-x_j).
\end{equation}
Let $d$ be the degree of $P$ and $e=n-2-d$ that of $R$. We say that the
solution belongs to \emph{family} $d$. In physics $d+1$ is the number of
the sector. Conversely, \eqref{eq:maps} always gives momenta with sum zero
and a solution. For general momenta there are $(n-3)!$ solutions, all
different, and $A(n-3,d-1)$ of them are in family
$d$~\cite{CHYthree,MPS}.

\lead{The line}
Fix general $\lambda_i$, and choose three general rows
$\beta,\gamma,\delta\in\C^n$ with
$\sum\beta_i\lambda_i=\sum\gamma_i\lambda_i=\sum\delta_i\lambda_i=0$. At
the time $t$ let $\til i=(\beta_i,\gamma_i+t\delta_i)$. Since a linear map
of all $\til i$ changes no solution, $t=\infty$ is a time like any other,
with $\til i=(\beta_i,\delta_i)$. Every $[ij]$ is linear in $t$. So a
homogeneous polynomial of degree $D$ in the $[ij]$ has $D$ zeros on the
line, counted with multiplicity, unless it vanishes on the whole line.

A coincidence that needs two conditions does not happen on a general line.
For example, no $\lambda_i$ and no $\til i$ becomes zero.

\section{When solutions meet}\label{sec:meet}

Follow all solutions of family $d$ through all times $t$. They form a
curve. Adding finitely many points and separating branches we get a smooth
closed curve $C_d$, which covers the sphere of all $t$ with $A(n-3,d-1)$
sheets.

\lead{Crossings}
Suppose that the two polynomials in $P$ have a common zero $a$, so that
$P=(x-a)Q$. Then $K=Q\cdot((x-a)R)^T$, and the same solution belongs to
family $d-1$ as well. So family $d$ meets family $d-1$ where the resultant
$\rP$ of the two polynomials in $P$ is zero. In the same way it meets
family $d+1$ where $\rR=0$. A solution in two families that are not
neighbors needs two common zeros, and this does not happen on a general
line. Nor does $\rP=0$ for $d=1$, since then all $\lambda_i$ would be
parallel.

\lead{Folds}
Let $\Phi$ be the symmetric matrix with the entries $s_{ij}/(x_i-x_j)^2$
for $i\ne j$ and with all row sums zero. Solutions merge only where
\[
 \Phid=\frac{\text{minor of }\Phi\text{ without the rows and columns }
 i,j,k}{\bigl((x_i-x_j)(x_j-x_k)(x_k-x_i)\bigr)^2}
\]
is zero. This number does not depend on $i,j,k$, and it is the denominator
of the contribution of a solution~\cite{CHY}. The next two lemmas are proved
in Section~\ref{sec:proofs}.

\begin{lemma}\label{lem:zeros}
Take a point of $C_d$ on a general line where the $x_i$ are apart. There
$\rP$ and $\rR$ have at most simple zeros. If exactly $r\ge1$ solutions of family
$d$ come together at this point, then $\Phid$ has a zero of order $r-1$, plus
one if the point is a crossing.
\end{lemma}

\lead{Splits}
Let $S$ be a set of $s$ particles, $2\le s\le n-2$. Their momenta add up to
a matrix with the determinant $s_S$, the sum of all $s_{ij}$ with $i<j$ in
$S$. It is linear in $t$ and vanishes at a single time $t_S$. At this time
some solutions split: the $x_a$ with $a\in S$ run together while the
others stay apart. In the limit there are two smaller solutions, one for
$S$ and one for the other particles. Each has one more particle, which
carries the missing momentum.

\begin{lemma}\label{lem:split}
On a general line the $x_i$ stay apart at all finite times, except for the
solutions that split at a time $t_S$. At $t_S$ exactly $N_{s,p}$ members of
family $d$ split so that $P$ has degree $p$ on the side of $S$ and $d-p$ on
the other side. Near each of them $C_d$ has a local coordinate
$\varepsilon$ with $x_a=\varepsilon y_a$ for $a\in S$. The orders in
$\varepsilon$ are
\[
 \begin{array}{l@{\qquad}l}
 p^2&\text{for }\rP,\text{ when $P$ is scaled to have a finite limit other than zero,}\\
 -p&\text{for }c_i\text{ with }i\in S,\text{ and }0\text{ for the others,}\\
 3-2s&\text{for }\Phid.
 \end{array}
\]
\end{lemma}

\section{Two functions that count}\label{sec:count}

A rational function on a closed curve has as many zeros as poles. We use
two functions on $C_d$. Choose two particles $i\ne j$ and let
\[
 G=\rP\,(c_ic_j)^d\,(x_i-x_j)^{d^2},\qquad
 I=\bigl(\Phid\bigr)^{n-1}\prod_{a<b}(x_a-x_b)^4 .
\]
M\"obius maps do not change them, except for the sign of $G$, and neither do
rescalings of $P$, $R$ and the $c_i$ that respect \eqref{eq:maps}. So both are
functions on $C_d$, and we may compute their orders in any coordinate $x$.

\lead{At $t=\infty$}
All solutions are different there, and their $x_i$ are apart. Since the
$\lambda_i$ are fixed, $P$ and the $c_i$ stay finite, and $G$ has neither a
zero nor a pole. All $s_{ij}$ grow like $t$, hence $\Phid$ grows
like $t^{n-3}$. So $I$ has a pole of order $(n-1)(n-3)$ at each of the
$A(n-3,d-1)$ points.

\lead{At a split}
By Lemma~\ref{lem:split} the order of $G$ is $p^2$, minus $dp$ for each of
the particles $i,j$ in $S$, plus $d^2$ if both are in $S$. This is $p^2$ if
neither is in $S$, and $-p(d-p)$ if one of them is. We can describe each
split by the side without $j$. There are $\binom{n-2}s$ such sets $S$ of
size $s$ without $i$, and $\binom{n-2}{s-1}$ with $i$. The order of $I$ is
\[
 (n-1)(3-2s)+4\tbinom s2=3(n-1)-2s(n-s).
\]

\lead{At all other points}
By Lemma~\ref{lem:zeros} $G$ has a simple zero at each of the $X_d$
crossings with family $d-1$ and no others. The zeros of $I$ at the crossings
and folds have the total order $(n-1)(F_d+X_d+X_{d+1})$.

\smallskip
Now we add up the orders. For $G$ we get
\[
 X_d+\sum_{s,p}\Bigl[\tbinom{n-2}sp^2-\tbinom{n-2}{s-1}p(d-p)\Bigr]N_{s,p}=0,
\]
and this is the first formula of Theorem~\ref{thm:each}. For $I$ we sum over
all sets $S$. This counts every split twice. So
\[
 (n-1)(F_d+X_d+X_{d+1})-(n-1)(n-3)A(n-3,d-1)
 +\tfrac12\sum_{s,p}\tbinom ns\bigl[3(n-1)-2s(n-s)\bigr]N_{s,p}=0.
\]
Since $\binom ns\,s(n-s)=n(n-1)\binom{n-2}{s-1}$, division by $n-1$ gives
the second formula.

\section{All families together}\label{sec:all}

\lead{Proof of Theorem~\ref{thm:all}}
The sum of $A(m,p-1)$ over $p$ is $m!$. If we choose a permutation of $m\ge2$ numbers at random, then $p$ is one more
than the number of descents, with mean $(m+1)/2$ and variance $(m+1)/12$.
For $m=0$ and $m=1$ we have $p=1$. So the sums of $p\,A(s-2,p-1)$ and
$p^2A(s-2,p-1)$ over $p$ are
\[
 \mu_s=\frac{(s-1)!}2\quad(s\ge3),\qquad
 \sigma_s=\frac{(s-1)!\,(3s-2)}{12}\quad(s\ge4),\qquad
 \mu_2=\sigma_2=\sigma_3=1 .
\]
By Theorem~\ref{thm:each} the number of all crossings is the difference of
\[
 \sum_{s=2}^{n-2}\binom{n-2}{s-1}\mu_s\mu_{n-s}=\frac{(n-2)!\,(n-1)}4
\]
and
\[
 \sum_{s=2}^{n-2}\binom{n-2}s\,\sigma_s\,(n-s-2)!
 =(n-2)!\Bigl[\frac{n-3}4-\frac{H_{n-2}-1}6+\frac13-\frac1{36}\Bigr].
\]
In the second sum the terms are $(n-2)!\,\sigma_s/s!$. The last two numbers
in the bracket correct the terms for $s=2$ and $s=3$. The difference is the first
formula of Theorem~\ref{thm:all}. For the second we need, with $m=n-3$,
\[
 \sum_{s=2}^{n-2}\frac1{(s-1)(n-s-1)}=\frac{2H_m}{n-2},\qquad
 \sum_{s=2}^{n-2}\frac1{s(s-1)(n-s)(n-s-1)}=\frac{4H_m+2m}{n(n-1)(n-2)} .
\]
Both follow from partial fractions. By Theorem~\ref{thm:each} the sum of all
$F_d+X_d+X_{d+1}$ is
\[
 m\,m!+2n\,m!\,H_m-\tfrac32\,m!\,(4H_m+2m)=2m\,m!\,(H_m-1).
\]

The same calculation with all $(n-3)!$ solutions at once works for general
numbers $s_{ij}$. Then there are only folds, and it gives Ryabinky's total in
a few lines.

\lead{Proof of Theorem~\ref{thm:other}}
Move the $\lambda_i$ instead of the $\til i$, and count the zeros and poles
of $G$ on family $d$ again. Both lemmas hold in the same way. A set $S$ with $3\le s\le n-3$ gives the same
orders and the same number of solutions as before. Three things change.

On the old line a pair $S=\{a,b\}$ splits off when $\til a$ and $\til b$
become parallel. Then $p=1$, and the number of solutions is $A(n-4,d-2)$.
One pair contains both $i$ and $j$ and gives the order $(d-1)^2$, each of
$2(n-2)$ pairs contains one of them and gives $-(d-1)$, and each of the
$\binom{n-2}2$ others gives $1$. On the new line $\lambda_a$ and
$\lambda_b$ become parallel. Then $p=0$, and the number of solutions is
$A(n-4,d-1)$. The pair of $i$ and $j$ gives $d^2$ and all others give $0$.
Finally, one of the two polynomials in $P$ now grows like $t$. So $G$ has a
pole of order $d$ at each of the $A(n-3,d-1)$ points with $t=\infty$.

The difference of the two sums shows that $X_{n-1-d}-X_d$ is
\[
 d\,A(n-3,d-1)-d^2A(n-4,d-1)
 +\Bigl[(d-1)^2-2(n-2)(d-1)+\tbinom{n-2}2\Bigr]A(n-4,d-2).
\]
With $A(n-3,d-1)=d\,A(n-4,d-1)+(n-2-d)\,A(n-4,d-2)$ this becomes
Theorem~\ref{thm:other}.

\section{Proofs of the two lemmas}\label{sec:proofs}

\lead{General lines}
Let $Z$ be the space of all $(x_i,c_i,P,R)$ in family $d$ with different
$x_i$ and $c_i\ne0$, where M\"obius maps and rescalings are divided out. We
may fix $x_1,x_2,x_3$ and $c_1$. So $Z$ is smooth and irreducible, and its
dimension is $4n-4$. Let $M$ be the space of all momenta
$(\lambda,\tilde\lambda)$ with sum zero for which at least one of the two
$2\times n$ matrices has rank two. It is smooth and has the same dimension.
If we leave out a set of codimension $n-2$ in $Z$, equation \eqref{eq:maps}
is a map $\pi\colon Z\to M$.

The point at the time $t$ on a line depends on
$(\lambda,\beta,\gamma,\delta,t)$, and this map to $M$ is a submersion. So
we can pull it back along $\pi$ and use Sard's theorem. For a general line
the preimage of the line in $Z$ is a smooth curve. It misses a given set of
codimension two. It meets a given hypersurface only in smooth points, and is
never tangent to it. This preimage is the part of $C_d$ where the $x_i$
are apart. Indeed, if the $x_i$ have different limits at a finite time, then
$K$ has a limit, and so have $P$, $R$ and the $c_i$, because no
$\lambda_i$ and no $\til i$ is zero.

\lead{Proof of Lemma~\ref{lem:zeros}}
The resultants $\rP$ and $\rR$ are irreducible polynomials in the
coefficients of $P$ and $R$. So they have only simple zeros on a general
line.

Let $J$ be the determinant of the derivative of $\pi$. On $Z$ we use the
coordinates $x_4,\dots,x_n$, $c_2,\dots,c_n$ and the coefficients of $P$ and
$R$. On $M$ we use the volume in the space of all $(\lambda,\tilde\lambda)$,
divided by that of the four equations $\sum\lambda_i\til i^{\,T}=0$. On
$C_d$ the number $J$ is the derivative of $t$ with respect to a local
coordinate, up to a factor without zeros. So it has order $r-1$ where $r$
solutions merge. We show that
\begin{equation}\label{eq:factor}
 \Phid=u\;J\;\rP\;\rR,
\end{equation}
where $u$ is a number other than zero times whole powers of the $c_i$ and the
$x_i-x_j$. This proves the lemma. Cachazo showed that both resultants divide the determinant, and
found the factor $J$ in examples~\cite{Ca}.

First let $\rP$ and $\rR$ be different from zero at a point of $Z$. Then
$K(x)$ has rank one for every $x$ on the sphere. Suppose that the momenta
and the $x_i$ depend on parameters, or on nilpotent variables, and solve
\eqref{eq:scattering}. Then $\det K=0$, and the image of $K$ is still a line
bundle on the sphere. Line bundles on the sphere have no deformations. So
$K=PR^{\,T}$ with $P$ and $R$ that depend on the same parameters. They are
unique up to a common factor, and \eqref{eq:maps} gives the $c_i$. So near
our point equation \eqref{eq:scattering} and the space $Z$ describe the same
smooth space. The determinant of its projection to $M$ is $J$ in one
description and $\Phid$ in the other, up to factors without zeros.

So $\Phid/J$ has zeros and poles on $Z$ only where $\rP\,\rR=0$. Since the
resultants are irreducible, $\Phid=u\,J\,\rP^\alpha\rR^{\alpha'}$ with whole
numbers $\alpha$ and $\alpha'$, and with $u$ as above. Now multiply $P$ by a number $q$ and keep
the $x_i$, the $c_i$ and $R$. Then all $\lambda_i$ are multiplied by $q$. So
$\Phid$ is multiplied by $q^{2(n-3)}$ and $\rP$ by $q^{2d}$. The volume form
of $M$ is multiplied by $q^{2n-4}$ and that of $Z$ by $q^{2d+2}$, hence $J$
by $q^{2(n-3-d)}$. The factor $u$ does not change. This gives $\alpha=1$, and $\alpha'=1$ follows in the
same way.

\lead{Proof of Lemma~\ref{lem:split}}
\emph{Where solutions split.} Suppose that the $x_i$ do not stay apart when
$t$ goes to a finite time $t_0$. After a M\"obius map the $x_a$ of some set
$S$ with $2\le s\le n-2$ go to zero, and the others do not. Multiply
\eqref{eq:scattering} by $x_a$ and add over $a\in S$. This gives
\begin{equation}\label{eq:sum}
 s_S+\sum_{a\in S,\;b\notin S}\frac{s_{ab}\,x_a}{x_a-x_b}=0,
\end{equation}
so $s_S=0$ at $t_0$. On a general line different splits have different
times. So there is only one split at $t_0=t_S$. Keep one $x_a$ at $0$, call another
one $\varepsilon$, and put $x_a=\varepsilon y_a$. Then the $y_a$
have different finite limits, and so have the $x_b$.

\emph{The two sides.} Multiply the equations for $a\in S$ by $\varepsilon$.
In the limit we get
\[
 \sum_{\substack{a'\in S\\a'\ne a}}\frac{s_{aa'}}{y_a-y_{a'}}=0\quad(a\in S),\qquad
 \sum_{\substack{b'\notin S\\b'\ne b}}\frac{s_{bb'}}{x_b-x_{b'}}+\frac1{x_b}\sum_{a\in S}s_{ab}=0
 \quad(b\notin S).
\]
These are the equations for $S$ with one more particle at infinity, and for
the other particles with one more particle at $0$. It carries the
momentum $\pm k$, where $k$ is the sum of the momenta in $S$. Let $p$ and
$q$ be the families of the two smaller solutions, and let $P_1,R_1$ and
$P_2,R_2$ be their polynomials. In the limit $K(x)$ becomes $x^{s-1}$ times
the matrix of the second solution, and
$\varepsilon^{1-s}K(\varepsilon y)$ becomes a multiple of the matrix of the
first one. In between, for $|\varepsilon|\ll|x|\ll1$, it is close to a
multiple of $x^{s-1}k$, and no entry of $k$ is zero. So the first polynomial in $P$ has no zeros there. It has $p$ zeros closer
to $0$, as many as the first polynomial in $P_1$. So if $P$ has a finite limit other than zero, then this limit is a multiple of $x^pP_2(x)$,
and $\varepsilon^{-p}P(\varepsilon y)$ goes to a multiple of $P_1(y)$.
Hence $d=p+q$, and \eqref{eq:maps} gives the orders of the $c_i$. Each of
the two polynomials in $P$ has $p$ zeros that go to zero like
$\varepsilon$. So $p^2$ of the $d^2$ differences of zeros in $\rP$ are
of order $\varepsilon$.

The momenta on both sides are general, since we can choose $k$ first and
then each side freely. So there are $A(s-2,p-1)$ solutions
on the side of $S$ and $A(n-s-2,q-1)$ on the other side. This is also true
when one side is a pair $\{a,b\}$. Then $\til a$ and $\til b$ are parallel at
$t_S$, since the $\lambda_i$ are fixed. So on this side $R$ is constant and $P$
has degree one.

\emph{Every pair of smaller solutions occurs once.} Fix one $y_a=0$ and
another $y_a=1$, and two of the $x_b$. The left sides of \eqref{eq:scattering} satisfy three linear
relations. So we may replace the four equations for these particles by
\eqref{eq:sum}. For given $(\varepsilon,t)$ near
$(0,t_S)$ the other $n-4$ equations determine the other $y_a$ and $x_b$ as
smooth functions, since the smaller solutions are simple. Then
\eqref{eq:sum} reads
\[
 s_S(t)=\varepsilon\,C(\varepsilon,t),\qquad
 C(0,t_S)=\sum_{a\in S,\;b\notin S}\frac{s_{ab}\,y_a}{x_b}=:C_0 .
\]
Since $s_S(t)$ is linear in $t$ and not constant, this gives $t$ as a
function of $\varepsilon$. So each pair of smaller solutions belongs to one
smooth piece of $C_d$ with the coordinate $\varepsilon$. Below we see that
$C_0\ne0$. So this piece covers every time near $t_S$ once, and it belongs to
one member of family $d$.

\emph{The determinant.} Up to sign, $\Phid$ is the determinant of the
second derivatives of $F=\sum_{i<j}s_{ij}\log(x_i-x_j)$ when three of the
$x_i$ are fixed, divided by the square of their differences. Fix one $x_a=0$ with $a\in S$ and two of the $x_b$. In
the coordinates $\varepsilon$, $y_a$ and $x_b$ we have
\[
 F=s_S\log\varepsilon+F_1(y)+F_2(x)+\varepsilon\,(\dots).
\]
The second derivative in $\varepsilon$ is $-s_S/\varepsilon^2+\dots=
-C_0/\varepsilon+\dots$, and the second derivatives of $F_1$ and $F_2$ have
determinants other than zero. So the determinant has order $-1$ in these coordinates.
The change to the coordinates $x_a$ multiplies it by
$\varepsilon^{-2(s-2)}$, which gives the order $3-2s$.

\emph{$C_0$ is not zero.} Write $k=\mu\nu^T$. Scale the polynomials so that
\[
 \begin{aligned}
 P_1&=\mu y^p+\mu_1y^{p-1}+\dots, & R_1&=\nu y^{s-1-p}+\nu_1y^{s-2-p}+\dots,\\
 P_2&=\mu+\mu_2x+\dots, & R_2&=\nu+\nu_2x+\dots.
 \end{aligned}
\]
Comparing coefficients in the matrices $K$ of both sides we find
\[
 C_0=\an{\mu\,\mu_1}[\nu\,\nu_2]+\an{\mu\,\mu_2}[\nu\,\nu_1].
\]
Now apply linear maps $g$ and $\tilde g$ of determinant one to the spinors of
the particles in $S$, with $g\mu=\theta\mu$ and
$\tilde g\nu=\theta^{-1}\nu$. They keep $k$, so the sum of all momenta stays
zero and both smaller solutions stay solutions. The first term of $C_0$ is
multiplied by $\theta^{-2}$ and the second by $\theta^2$. So $C_0=0$ is an
additional condition, unless both terms are zero for all momenta. Since $p\ge1$ and
$q\ge1$, this happens only if $R_1$ and $R_2$ are both constant. Then both
sides are pairs, and $n=4$. \hfill$\square$

\section{What was known}\label{sec:known}

Cachazo and Zhang called the sums over single families scalar
blocks~\cite{CZ}. They found that neighbors share the false poles, which
come from the two resultants. We only add their number.

For general numbers $s_{ij}$ there are no families, and two solutions merge
when one polynomial is zero. Kayser, Kretschmer and Telen computed its
degrees $4$, $30$, $208$ and $1540$ for $n=5,6,7,8$~\cite{KKT}, and Ryabinky
found the degree for all $n$~\cite{RyA}. It is the second formula
of Theorem~\ref{thm:all}, or twice that in the momenta
\cite[Theorem~3.1]{Ry}. In four dimensions the polynomial is a product of one
irreducible factor for the folds of each family with more than one member,
and of the square of one for the crossings of each pair of neighbors
\cite[Theorem~3.3]{Ry}. Theorems~\ref{thm:each} and~\ref{thm:other} add their
degrees.

The sizes $A(n-3,d-1)$ of the families were conjectured in \cite{SV} and
proved in \cite{CHYthree}. Apart from $d=2$, the mirror case $d=n-3$ and the
total we did not find these counts in the literature.

\pdfbookmark[1]{Checking the calculation}{paper.checks}
\section*{Checking the calculation}
For a first check compute $X_2=3$, $X_3=6$ and $F_2=12$ for six particles,
and compare with Figure~\ref{fig:real}. Four programs in the source
folder \data{checks} test the results. None of them is part of a proof.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Program&Calculation\\
\midrule
\data{counts.py}&All formulas and Table~\ref{tab:counts}, for up to 40 particles.\\
\data{direct.py}&A count without the formulas on one line, for 5 to 8 particles, modulo a prime.\\
\data{steps.py}&Equation \eqref{eq:factor} for up to 8 particles, where $u$ is always a number. For 6 and 7 particles\\
&the orders at $t=\infty$, at all splits and at a crossing of each pair of neighbors.\\
\data{line.py}&The line of Figure~\ref{fig:real} in whole numbers, with 21 real and different times.\\
\bottomrule
\end{tabular}
\end{center}
Run \data{python3 -B build.py -{}-checks-only}. This also tries wrong
formulas, which must fail.
\begingroup\small
\pdfbookmark[1]{References}{paper.references}

\endgroup

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2027 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}

\end{document}